\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[left=27mm,right=27mm,top=24mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A counterexample to Lee's conjecture on apex hypergraphs},
 pdfauthor={Bernardo Quintero},
 pdfsubject={Zarankiewicz problems, Sidorenko exponents and supersaturation},
 pdfkeywords={extremal hypergraph theory, loose triangle, Sidorenko, Lean}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\FF}{\mathbb F}
\newcommand{\EE}{\mathbb E}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\homc}{\operatorname{hom}}
\newcommand{\inj}{\operatorname{inj}}
\newcommand{\fall}[2]{[#1]_{#2}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[1]
\title{\bfseries A counterexample to Lee's conjecture\\on apex hypergraphs}
\author{Bernardo Quintero\\[-1pt]\small\href{mailto:bernardo.quintero@gmail.com}{bernardo.quintero@gmail.com}}
\date{}
\begin{document}
\maketitle
\vspace{-2.3em}
\begin{abstract}
Does the Sidorenko exponent of a hypergraph predict the extremal
number after adjoining many apices? We give a counterexample with
a fixed gap in the exponent. For the $4$-uniform loose triangle $F$,
adjoin each of $t$ new vertices separately to its three edges.
The resulting $5$-graph has extremal number
$\Theta(t^{1/3}n^{14/3})$ uniformly for $3376\le t\le n$.
For fixed large $t$ the predicted exponent is $33/7$.
The key step is to count common apices with weights that cancel
when we exchange two vertices of a host edge. The same argument
gives the Sidorenko inequality for two or more apices and a lower
bound on labelled copies. We formalize the main results in Lean.
\end{abstract}

\section{The predicted exponent}

How many edges can a hypergraph have if no $t$ vertices have a given
hypergraph $J$ in their common link? Hyunwoo Lee proposed that the
answer, for large fixed $t$, is governed by the least possible density
of homomorphisms from $J$ into a host of given edge density. We show
that for a loose triangle the three edges interact more strongly in
a common link than this prediction allows.

For an $r$-uniform hypergraph (an $r$-graph) $J$, let $J(t)$ have $t$ additional vertices $a_1,\ldots,a_t$
and edges $e\cup\{a_i\}$ for $e\in E(J)$ and $1\le i\le t$.
All hypergraphs are finite and simple. We write $\ex(n,H)$ for the maximum
number of edges in a hypergraph on $n$ vertices of the same uniformity
as $H$ containing no injective copy of $H$. The host need not be
partite, and any of its vertices may play the role of an apex.

For $r$-graphs $J,G$ with $n=|V(G)|\ge1$, write
\[
 p(G)=\frac{r!\,|E(G)|}{n^r},\qquad
 t_J(G)=\frac{\homc(J,G)}{n^{|V(J)|}}.
\]
A homomorphism sends each edge onto an edge. For an $r$-partite $J$ with
at least one edge, its Sidorenko exponent in Lee's convention is
\[
 s(J)=\sup_{0<p(G)<1}\frac{\log t_J(G)}{\log p(G)} .
\]
In particular, $J$ is Sidorenko if $t_J(G)\ge p(G)^{|E(J)|}$ for every $G$.

Lee~\cite[Theorem~1.8]{Lee} proved the upper bound
$\ex(n,J(t))=O_{J,t}(n^{r+1-1/s(J)})$ for an $r$-partite base $J$.
His Conjecture~6.4 \cite[p.~20]{Lee} asks for a positive integer $C_J$
such that for all $t>C_J$,
\[
               \ex(n,J(t))=\Omega_J\big(n^{\,r+1-1/s(J)}\big).
\]
Lee states the conjecture for a base of uniformity one less than
the host, without a partiteness restriction. We use only the
partite case. Chen, Liu, Yang and Ye~\cite[Conjecture~1.2, p.~2]{CLYY}
ask whether, for every $r$-partite $r$-graph $J$ and all $t\ge C(J)$,
\begin{equation}\label{eq:prediction}
             \ex(n,J(t))=\Theta_{J,t}\big(n^{\,r+1-1/s(J)}\big).
\end{equation}
The lower constant here may depend on $t$.
Their Theorem~1.3 gives the lower bound with $|E(J)|$ in place of
$s(J)$ and hence settles \eqref{eq:prediction} for Sidorenko bases.

Let $F$ have three centres $x,y,z$ and three disjoint pairs $P,Q,R$
of additional vertices. Its edges are
\[
     \{x,y\}\cup P,\qquad \{x,z\}\cup Q,\qquad \{y,z\}\cup R.
\]
This is the $4$-uniform loose triangle. It is $4$-partite, since one can
give the centres distinct colours and use the two missing colours on
each private pair.

\begin{theorem}\label{thm:main}
For $n,t\ge1$ we have
\begin{equation}\label{eq:upper}
  120\,\ex(n,F(t))\le (t-1)^{1/3}n^{14/3}+84n^4.
\end{equation}
For $3376\le t\le n$,
\begin{equation}\label{eq:lower}
  \ex(n,F(t))\ge \frac{t^{1/3}n^{14/3}}{48000}.
\end{equation}
\end{theorem}

\begin{corollary}\label{cor:counter}
The $4$-uniform loose triangle $F$ is a counterexample to
Conjecture~6.4 of Lee and to Conjecture~1.2 of Chen, Liu, Yang and Ye.
For every fixed integer $t\ge1$,
\[
            \lim_{n\to\infty}
            \frac{\ex(n,F(t))}{n^{5-1/s(F)}}=0.
\]
\end{corollary}
\begin{proof}
Nie and Spiro~\cite[Corollary~1.10]{NS} proved that $s(F)=7/2$.
Their convention records the excess over the number of edges,
here $1/2$. Thus the predicted exponent exceeds the upper exponent by
\[
              \left(5-\frac{2}{7}\right)-\frac{14}{3}
                   =\frac{33}{7}-\frac{14}{3}=\frac{1}{21}.
\]
By \eqref{eq:upper}, the ratio is $O_t(n^{-1/21})$. This rules out
a positive lower constant even if chosen separately for each $t$.
\end{proof}

Only the upper bound is needed for the counterexample.
One can even see $s(F)>3$ from a single host. On one four-edge
there are $4\cdot3\cdot2\cdot2^3=192$ homomorphisms, since the three
centres must have distinct images. Hence
$t_F=192/4^9=(8/9)(24/4^4)^3$.

For comparison, Frankl and F\"uredi~\cite[Theorem~3.3]{FF} proved that
$\ex(n,F)=\binom{n-1}{3}$ for all sufficiently large $n$. They call $F$
a special triangle. Substitution into Geneson's bound for
$K_{F,t}=F(t)$~\cite[Theorem~2.6]{Geneson} gives
$O_t(n^{5-1/t})$ for each fixed $t\ge2$. This gives a stronger upper
bound for $t=2$ and the same power for $t=3$. For larger fixed $t$,
\eqref{eq:upper} saves a positive power of $n$ over that estimate.

The exponent of \eqref{eq:lower} for large fixed $t$ already follows
from \cite[Theorem~1.3]{CLYY}. For this base their displayed sufficient
condition is $t>3^{15}45^{1+\log 6}\,6!\approx 4.26\cdot10^{14}$
(with natural logarithms). Our construction gives the uniform factor
$t^{1/3}$ starting at $3376$. We do not know the least sufficient $t$.

\paragraph{The three-uniform triangle.}
A qualitative failure of \eqref{eq:prediction} can also be deduced from
earlier work for a different base, the three-uniform loose triangle $L$
of \cite[\S9]{CLYY}. This triangle has one private vertex per edge
and $s(L)=4$ by \cite[Corollary~1.10]{NS}.
By the triforce theorem of Fox, Sah, Sawhney, Stoner and Zhao
\cite[Theorem~1.4]{FSSSZ}, its homomorphism density at edge density $u$
is at least $g(u)$ with $g(u)/u^4\to\infty$ as $u\downarrow0$.
Here $g$ is the minimum over hosts of density at least $u$.

Indeed, take an $L(t)$-free $4$-graph on $n$ vertices, with $t$ fixed.
The densities $u_a$ of its vertex links, each on all $n$ vertices,
average to the host density. Summing over links gives
\[
 n^6\sum_a g(u_a)\le\sum_a\homc(L,\operatorname{link}(a))
                  \le(t-1)n^6+\binom62 n^6.
\]
An injective base admits at most $t-1$ apices. The second term counts maps with at least
one collision by choosing a colliding pair and allowing any apex. For every $K>0$
choose $\delta>0$ so that $g(u)\ge Ku^4$ for $0\le u\le\delta$.
Only $O_{K,t}(1)$ links have density above $\delta$, since
$g(\delta)>0$. Applying H\"older's inequality to the remaining links shows
that the host density is at most
\[
             \left(\frac{t+14}{Kn}\right)^{1/4}+O_{K,t}(1/n).
\]
First let $n$ tend to infinity with $K$ fixed, then let $K$ grow.
It follows that $\ex(n,L(t))=o(n^{15/4})$. The precise power for this base is still
open. For $F$, Theorem~\ref{thm:main} gives a fixed power saving
and matching bounds.

\subsection{The common apex count}

Fix an $n$-vertex $5$-graph $G$ and put $p=120|E(G)|/n^5$.
For a map $f:V(F)\to V(G)$, let $d_0(f)$ be the number of vertices $a$
such that $f(e)\cup\{a\}\in E(G)$ for all three edges $e$ of $F$. All
such $a$ lie outside the image of $f$. Set $d_1(f)=d_0(f)$ if $f$ is
injective and $d_1(f)=0$ otherwise. Write $u_+=\max(u,0)$ and
\[
            s_j=n(p-84j/n)_+^3\qquad(j=0,1).
\]

\begin{theorem}\label{thm:moment}
For each $j\in\{0,1\}$ and each real $\beta\ge3/2$,
\begin{equation}\label{eq:moment}
              \sum_{f:V(F)\to V(G)} d_j(f)^\beta
                    \ \ge\ n^9s_j^\beta .
\end{equation}
\end{theorem}

If $G$ avoids $F(t)$, each $d_1(f)$ is at most $t-1$. Taking
$\beta=3/2$ gives $s_1\le t-1$, proving \eqref{eq:upper}.
For counting, let $\inj$ denote the number of labelled embeddings and set
$\fall{u}{t}=\prod_{i=0}^{t-1}(u-i)_+$.

\begin{corollary}\label{cor:count}
For all $t\ge2$,
\[
   \homc(F(t),G)\ge n^{9+t}p^{3t},\qquad
   \inj(F(t),G)\ge n^9\fall{s_1}{t}.
\]
Thus $F(t)$ is Sidorenko even though its base has positive gap.
\end{corollary}
\begin{proof}
The homomorphism count is $\sum_f d_0(f)^t$, so the first conclusion
is immediate. For the second, take $D=d_1(f)$ with $f$ uniform among
all $n^9$ maps and write $s=s_1$. Then
$\EE D^2\ge s^2$ and $\EE D^2\ge s\EE D$ by Cauchy--Schwarz.
For $s\le1$ the claim is trivial. For $s>1$ we have
\[
  \EE\fall{D}{2}=\EE D^2-\EE D
        \ge (1-1/s)\EE D^2\ge s(s-1).
\]
For $k\ge2$, monotonicity of $\fall{D-1}{k-1}$ in $D$ gives
\[
   (D-s)\fall{D}{k}\ge (D^2-sD)\fall{\lfloor s\rfloor-1}{k-1}.
\]
Indeed $\fall{D}{k}=D\fall{D-1}{k-1}$ and the sign changes at $s$.
Taking expectations shows that
$\EE\fall{D}{k+1}\ge(s-k)_+\EE\fall{D}{k}$, using nonnegativity when
$s<k$. Induction finishes the proof since the $t$ distinct apices
for any fixed injective base can be chosen in $\fall{D}{t}$ ways.
\end{proof}

\paragraph{Plan of the paper.}
Section~\ref{sec:exchange} proves the moment inequality by comparing
two orders of the same edge. Section~\ref{sec:construction} constructs
a dense host by colouring five-sets and deleting the edges that admit
too many common apices. Section~\ref{sec:base} gives a self-contained
proof of the known value $s(F)=7/2$.

\section{A weighted count and the exchange of two vertices}
\label{sec:exchange}

The difficulty is to choose a triangle of centre pairs in a common link.
We start from one ordered host edge, which supplies all three pairs. Its
first four entries need not occur in a typical copy. We compensate for
this bias by pairing the edge with the order that exchanges the first and
last vertices. The two correction factors are reciprocal.

Let $\mathcal E$ consist of the $M=120|E(G)|$ ordered edges of $G$.
In sums over $\mathcal E$ we write an edge as $(a,x,y,z,w)$.
Let $L(x,y,z,w)$ count the choices of $a$, let $D(a,x,y)$ count
the ordered pairs $(z,w)$ and put
\[
  B(x,y)=\sum_a D(a,x,y)=\sum_{z,w} L(x,y,z,w).
\]
Each of $L,D,B$ is symmetric.
For an ordered pair $P=(v,v')$ define
\[
       u(x,y;P)=\left(\frac{L(x,y,v,v')}{B(x,y)}\right)^{1/3}.
\]
A ratio with zero denominator is set to zero throughout this section.
Thus $\sum_P u(x,y;P)^3\le1$.

\subsection{From the fractional moment to three pair sums}

Fix $j\in\{0,1\}$. Identify a base map $f$ with $(x,y,z,P,Q,R)$ by fixing
an order on each private pair. Give it weight
\[
      U(f)=u(x,y;P)u(x,z;Q)u(y,z;R),\qquad W=\sum_f U(f)d_j(f).
\]
Summing over the three pairs separately gives $\sum_f U(f)^3\le n^3$.
Hölder's inequality yields
\begin{equation}\label{eq:holder}
                  W^3\le n^3\left(\sum_f d_j(f)^{3/2}\right)^2 .
\end{equation}
We claim that
\begin{equation}\label{eq:weight}
                 X^3\le n^7 W,\qquad X=(M-84jn^4)_+.
\end{equation}
Together these inequalities give $\sum_f d_j(f)^{3/2}\ge
X^{9/2}/n^{12}=n^9s_j^{3/2}$. Monotonicity of power means then proves
Theorem~\ref{thm:moment}. We may assume $X>0$.

Write $S(a,x,y,z)$ for the sum of $U(f)$ over $P,Q,R$ for which $a$
is an apex counted by $d_j(f)$. In particular $W=\sum_{a,x,y,z}S(a,x,y,z)$.
For $k\ge0$ define
\[
 C_k(a,x,y)=
   \min_{\substack{T\subseteq V(G)\\ |T|\le k}}
        \ \sum_{\substack{P:\,(a,x,y,P)\in\mathcal E\\P\cap T=\varnothing}}
                     u(x,y;P),
\]
where intersection with an ordered pair refers to its underlying set.
Choose one minimizer $T_k(a,x,y)$ for each triple and $k$. Then
\begin{equation}\label{eq:extend}
        S(a,x,y,z)\ge C_j(a,x,y)C_{3j}(a,x,z)C_{5j}(a,y,z).
\end{equation}
For $j=0$ the three choices are independent. For $j=1$, choose $P$ avoiding
$z$, then $Q$ avoiding $y$ and $P$, and finally $R$ avoiding $x,P,Q$.
An edge already avoids repetitions within itself. The three edge conditions
also force $a,x,y,z$ to be distinct. Each inner sum is at least its
minimum, proving \eqref{eq:extend}.

\subsection{Two estimates for a single ordered edge}

Each ordered edge $e=(a,x,y,z,w)\in\mathcal E$ gives three rows
of the form $(a,b,c;P;k)$, namely
\[
  (a,x,y;(z,w);j),\qquad
  (a,x,z;(y,w);3j),\qquad
  (a,y,z;(x,w);5j).
\]
For a row put $D_i=D(a,b,c)$, $B_i=B(b,c)$, $u_i=u(b,c;P)$,
$C_i=C_k(a,b,c)$ and define
\[
  A_i=\frac{B_i/n+2X/n^3}{3D_i},\qquad
  J_i=\begin{cases}
   D_i u_i/C_i &\text{if }P\cap T_k(a,b,c)=\varnothing,\\
   0&\text{otherwise}.
  \end{cases}
\]
Call the second case a miss and let $b(e)$ count the misses in the three
rows of $e$. For each row position $i$, summing over
ordered edges gives
\begin{equation}\label{eq:budgets}
  \sum_{\mathcal E} A_i\le (M+2X)/3,\qquad
  \sum_{\mathcal E} J_i\le M,\qquad
  \#\{\text{misses in row }i\}\le 2kn^4 .
\end{equation}
Indeed, for fixed $(a,b,c)$ with $D_i>0$ the first sum over completions
is $(B_i/n+2X/n^3)/3$, and the second is at most $D_i$ by the choice
of the minimizer. There are at most $2kn$ completions hitting it.
Now sum over at most $n^3$ triples and use $\sum_{b,c}B(b,c)=M$.
Every row position is a permutation of the five entries.

Set $L_0=L(a,x,y,z)$ and $L_1=L(x,y,z,w)$. Both are positive and
$u_i^3=L_1/B_i$ in \emph{each} row. The arithmetic--geometric mean
inequality therefore gives
\[
        (D_i u_i A_i)^3
       =\frac{L_1}{B_i}\left(\frac{B_i/n+2X/n^3}{3}\right)^3
       \ \ge\ L_1\frac{X^2}{n^7}.
\]
For $b(e)=0$ we have $C_iJ_i=D_i u_i$ in each row, since its complementary
pair has positive weight and avoids the minimizer. By \eqref{eq:extend},
\begin{equation}\label{eq:product}
   \frac{n^7 S(a,x,y,z)}{X^2L_0}
         \prod_{i=1}^3 A_i J_i \ \ge\ \frac{L_1}{L_0}
                      \qquad\bigl(b(e)=0\bigr).
\end{equation}

The normalization is easiest to see for $j=0$ in the idealized case
where every completion count has its random value. Substituting
$L=pn$, $D=pn^2$ and $B=pn^3$ gives $u=n^{-2/3}$, $C_i=pn^{4/3}$
and $S=p^3n^4$ for a fixed quadruple. All seven factors on the left
are then one. In an arbitrary host we control their sums instead.
The ratio on the right has a useful symmetry. Exchanging the two
outer vertices replaces it by its reciprocal.

\subsection{The cancellation}

Let $H(e)$ be the sum of the seven factors on the left
of \eqref{eq:product}, whether or not there is a miss.
For $e'=(w,x,y,z,a)$ the right side of \eqref{eq:product} becomes
$L_0/L_1$. When neither order has a miss, the product of all fourteen
factors is at least one. Their sum is at least fourteen. In all cases,
\[
         H(e)+H(e')\ge14(1-b(e)-b(e')).
\]
In summing the first factor of \eqref{eq:product} over $\mathcal E$,
the $L_0$ choices of $w$ cancel the denominator wherever $L_0>0$.
This part contributes at most $n^7W/X^2$. Since
$\sum_{\mathcal E} b(e)\le 2(j+3j+5j)n^4=18jn^4$,
summing and dividing by two gives
\[
   7M\le \sum_{\mathcal E} H(e)+14\sum_{\mathcal E} b(e)
   \le \frac{n^7 W}{X^2}+4M+2X+252jn^4 .
\]
By $3M-252jn^4=3X$ we obtain \eqref{eq:weight}, as claimed.

\section{A construction with a uniform bound in the number of apices}
\label{sec:construction}

We prove \eqref{eq:lower} by a symmetric polynomial colouring.
In the random algebraic approach of Bukh~\cite{Bukh} and
Chen, Liu, Yang and Ye~\cite{CLYY}, one controls the common solutions
of polynomial equations for each base. Here we fix one candidate apex
before exposing any equations. This permits a bound on the expected
number of edges we delete while retaining several colours together.

Assume $3376\le t\le n$. By Bertrand's postulate applied to
$\lceil 3 n^{1/3}\rceil$, choose a prime $q$ with
\[
                         3n^{1/3}\le q\le8n^{1/3}.
\]
Identify the $n$ vertices with any $n$ distinct points of $\FF_q^3$.
Let $\mathcal H$ be the vector space of polynomials in three variables
of total degree at most $15$ over $\FF_q$. For each $g\in\mathcal H$
choose an independent uniform $c_g\in\FF_q$. Colour every five-set $e$ by
\[
                \chi(e)=\sum_{g\in\mathcal H} c_g\prod_{v\in e}g(v).
\]
The formula is symmetric in the vertices, as required for an ordinary host.

\begin{lemma}\label{lem:surj}
For any injection of the nine base vertices, let $e_1,e_2,e_3$ be the
three image four-sets. Then the polynomials
\[
      P_i=\sum_{g\in\mathcal H} c_g\left(\prod_{v\in e_i}g(v)\right)g
                      \qquad(1\le i\le3)
\]
are independent and uniform in $\mathcal H$.
\end{lemma}
\begin{proof}
It suffices to show that the linear map from the coefficients to the
triple is onto. Any prescribed values on the nine points can be
interpolated in degree at most eight. For each point, multiply eight
affine linear functions, each zero at one of the others and nonzero at
the given point, and normalize.

Fix $i$ and a target $g\in\mathcal H$. Choose $\lambda\in\FF_q$ different
from zero and from all four values of $g$ on $e_i$. Interpolate $u$ with
value $\lambda$ on $e_i$. On the two private vertices of each other
edge prescribe respectively $0$ and the value of $g$ there. The remaining
values are arbitrary. Each of $u$ and $g-u$ is nonzero everywhere on $e_i$
and has a zero on each other edge. The column indexed by either polynomial is supported on coordinate
$i$ and its entry there is a nonzero scalar times that polynomial.
The image therefore contains both coordinate vectors and their sum,
with entry $g$. This also works if $u=g-u$, since the image is a
linear subspace. This proves surjectivity.
\end{proof}

\subsection{Marking an apex and deleting edges}

Fix an injection of the base and a vertex $a$ outside its image. We call
this pair a bad mark if more than $15^3=3375$ vertices $y$ outside
the image have the same three colours as $a$, in the same order.
We count $a$ among the possible $y$.

\begin{lemma}\label{lem:mark}
Fix an injective placement of $F$ in $\FF_q^3$ and an apex $a$ outside
its image. If $P_1,P_2,P_3$ are independent uniform polynomials of total
degree at most $15$ in three variables over $\FF_q$, then
\[
 \Pr\!\left(\big|\{y\in\FF_q^3:P_i(y)=P_i(a)
                  \text{ for }i=1,2,3\}\big|>3375\right)
 \le 10125/q^{15}.
\]
In particular the probability of a bad mark under the colouring above
is at most $10125/q^{15}$.
\end{lemma}
\begin{proof}
For a candidate $y$ outside the image the three colours are $P_i(y)$.
Lemma~\ref{lem:surj} therefore reduces the assertion about marks to
the displayed bound, which counts all points of $\FF_q^3$.
Expose the three independent random equations
\[
                 P_i(Y)-P_i(a)=0 \qquad (1\le i\le 3)
\]
one at a time, starting with affine three-space over
$\overline{\FF}_q$. After $i$ equations the sum of the degrees of
the irreducible components is at most $15^i$, by affine B\'ezout
\cite[Theorem~1.1]{LR}. This bound also holds for cuts that contain
a component.

Condition on the equations already exposed. On a positive-dimensional
component $Z$ of their zero set some coordinate $Y_j$ is nonconstant.
Then the fifteen functions $Y_j^k-a_j^k$, $1\le k\le 15$, are linearly
independent on $Z$. Indeed, any nonzero polynomial relation in that
coordinate would force its image to be a finite irreducible set, hence
a point. Thus the map $P\mapsto(P-P(a))|_Z$ has rank at least fifteen
over $\FF_q$, including when $Z$ is defined only over an extension.
The next equation vanishes identically on this component with
conditional probability at most $q^{-15}$.

Unless this happens on some positive-dimensional component, the
dimension drops at every step until it reaches zero. The final zero
set then has at most $15^3$ geometric points. A union bound over
three steps, each with at most $15^3$ components, proves the claim.
\end{proof}

There are at most $n^{10}$ marks. Since $q^3\ge27n$, the expected
number of bad marks is at most
\[
          \frac{10125n^{10}}{q^{15}}\le\frac{n^5}{1000}.
\]
Choose a colouring with at most this many bad marks. For every bad mark
discard the edge $e_1\cup\{a\}$. The remaining family $\mathcal C$ satisfies
\[
        |\mathcal C|\ge\binom n5-\frac{n^5}{1000}\ge\frac{n^5}{200},
\]
where $\binom n5\ge(n-4)^5/120\ge n^5/150$ for $n\ge3376$.

Let $h$ be the largest integer such that $3375 h^3<t$. Then
$1\le h\le q$ and $t^{1/3}\le15(h+1)\le30h$. Keep the $h$ most
frequent colours in $\mathcal C$. For any injection of the base,
there are at most $h^3$ ordered colour triples that can remain.
Each has at most $3375$ surviving apices. Indeed, if the triple had
more apices before deletion, its first edge was discarded for
every such apex. Hence there is no copy of $F(t)$, while the number
of retained edges is at least
\[
       \frac{h}{q}|\mathcal C|
          \ge \frac{t^{1/3}}{30}\cdot\frac{n^5}{1600 n^{1/3}} .
\]
This proves \eqref{eq:lower}.

\section{The exponent of the base}\label{sec:base}

We include a proof of the special case $s(F)=7/2$ of
Nie and Spiro~\cite{NS}. The two estimates below give a direct
comparison between the exponent in Lee's conjecture and the exponent
in Theorem~\ref{thm:main}.

\subsection{A count in a link}

Let $G$ be a $4$-graph on $n$ vertices, with $M=24|E(G)|>0$ ordered
edges. Write $D_{xy}$ for the number of ordered completions $(z,w)$
of $(x,y)$ and $d_{xyz}$ for the number of choices of $w$. Take
$(x,y,z,w)$ uniformly from the ordered edges. Then
\[
    \EE \frac{1}{D_{xy}}\le\frac{n^2}{M},
    \qquad \EE\log D_{xy}\ge\log(M/n^2),
\]
by counting active pairs and using Jensen's inequality. Conditional
on $x,y$, we have
\[
 \EE[d_{xyz}d_{xyw}\mid x,y]
  =\frac{\sum_{z,w:\,\{x,y,z,w\}\in E(G)}d_{xyz}d_{xyw}}{D_{xy}}
  \le \frac{(\sum_z d_{xyz})^2}{D_{xy}}=D_{xy}.
\]
Consequently $2\EE\log d_{xyz}\le\EE\log D_{xy}$. The private pairs
can be chosen independently for a homomorphism. Summing first over
the centre images gives
\begin{align*}
 \homc(F,G)
 &=\sum_{x,y,z} D_{xy}D_{xz}D_{yz}\\
 &\ge M\,\EE\left[\frac{D_{xy}D_{xz}D_{yz}}{d_{xyz}}\right]\\
 &\ge M\exp\big(3\EE\log D_{xy}-\EE\log d_{xyz}\big)
 \ge M\left(\frac M{n^2}\right)^{5/2}.
\end{align*}
The first inequality omits triples with no completion. We obtain
$t_F(G)\ge p(G)^{7/2}$, so $s(F)\le7/2$.

\subsection{A family of sparse hosts}

For the other direction we use a sphere construction of the type
studied by Gowers and Janzer~\cite{GJ}. Fix $k\ge3$, set $m=4^k$ and
put $[m]_0=\{0,\ldots,m-1\}$. The vertices are
$\{0,1,2,3\}\times[4m]_0^k$. Take a most frequent squared norm $r$ on
$[m]_0^k$ and use all edges
\[
         \{(i,x+id):0\le i\le3\},\qquad
         x,d\in[m]_0^k,\quad \|d\|^2=r .
\]
There are at most $k(m-1)^2+1\le m^3$ choices of the norm.
Any two vertices of an edge determine $d$ and $x$, so the number
of edges $e$ lies between $m^{2k-3}$ and $m^{2k}$.

The images of the centres of a homomorphism lie in three distinct
parts $i<j<\ell$, since each pair occurs in one edge. If the slopes
of their three pairs are $d_{ij},d_{j\ell},d_{i\ell}$, then
\[
            d_{i\ell}=\frac{j-i}{\ell-i}d_{ij}
                       +\frac{\ell-j}{\ell-i}d_{j\ell}.
\]
All three have squared norm $r$, so strict convexity forces all
three slopes to agree. The same holds for the intercepts. The whole
image is therefore contained in a single edge, giving at most $4^9e$
homomorphisms. With $n=4(4m)^k$ and logarithms to base four this gives
\[
   \log_4 p(G)\ge-2k^2-7k-4,\qquad
   \log_4 t_F(G)\le-7k^2-9k .
\]
The ratio $\log t_F(G)/\log p(G)$ is at least
$(7k^2+9k)/(2k^2+7k+4)$, which tends to $7/2$.
This completes the comparison.

\section*{Formal verification}

The \href{https://github.com/king-tero/lee-apex-counterexample}{companion repository}
contains the Lean 4.34.1 sources, the pinned Mathlib dependencies,
the printed statements and the proof export. The formalization defines
the extremal number as a maximum over all finite hosts and the
Sidorenko exponent as a supremum of density ratios. The main
declarations are in the namespace \texttt{Apex}.

\begin{center}
\begin{tabular}{ll}
\texttt{finite\_bound}, \texttt{lower} & Theorem~\ref{thm:main}\\
\texttt{vanishing}, \texttt{counterexample} & Corollary~\ref{cor:counter}\\
\texttt{fractional} & Theorem~\ref{thm:moment}\\
\texttt{sidorenko\_cone}, \texttt{supersaturation} & Corollary~\ref{cor:count}\\
\texttt{restrict\_surjective}, \texttt{uniform\_image} & Lemma~\ref{lem:surj}\\
\texttt{centered\_failure} & Lemma~\ref{lem:mark}\\
\texttt{sidorenko\_exact} & Section~\ref{sec:base}
\end{tabular}
\end{center}

For Section~\ref{sec:construction} the formalization adapts the affine
degree argument of~\cite{Quintero}. It proves the bounds on components
and finite zero sets from Mathlib in \texttt{Thresholds.Bezout},
without assuming the theorem of Lachaud and Rolland~\cite{LR}.
The comparison with the three-uniform triforce in Section~1 is
a separate deduction from~\cite{FSSSZ} and lies outside the formalization.

\paragraph{Disclosure.}
The author used AI in the research, Lean formalization, verification and writing of this work.

\end{document}